\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.76in,top=1.13in,headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\definecolor{navy}{HTML}{172D40}
\definecolor{sea}{HTML}{11665E}
\definecolor{graytext}{HTML}{506277}
\usepackage[colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
  pdftitle={Modular and blocked comparison of rational tensors},
  pdfauthor={David Gehring},pdfsubject={A common partition for the two-error preorder}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\sect}[1]{\section[#1]{\color{navy}#1}}
\newcommand{\lead}[1]{\textbf{\color{sea}#1}\enspace}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\M}{\preceq_{\mathrm M}}
\newcommand{\B}{\preceq_{\mathrm B,K}}
\newcommand{\pow}[2]{#1^{\otimes #2}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\repo}{https://github.com/skippyssk/BlockedTensorComparison}
\newcommand{\src}[2]{\href{\repo/blob/v1.0.0/#1}{\texttt{#2}}}
\newcommand{\eto}[2]{\href{https://hexagonmath.org/pdf/2612.04265v1\#page=#1}{#2}}
\begin{document}
\thispagestyle{first}
{\color{sea}\small\textsc{Research article}\hfill\href{\repo/releases/tag/v1.0.0}{Lean 4 formalization}}\par
{\color{sea}\hrule height 1.15pt}
\vspace{16pt}
{\color{navy}\fontsize{25}{29}\selectfont\bfseries Modular and blocked comparison\\of rational tensors\par}
\vspace{8pt}
{\large David Gehring}\par
\vspace{8pt}
\begingroup\small
\lead{Abstract.} We prove the inclusion left open in Appendix B.2 of Eto's
\emph{The Integers We Thought We Knew} (v1). A modular comparison of rational
tensors admits a finite catalogue of integral block maps that works for every
bounded seed partition. In fact, all summands may use the same coarsening,
and their rational dyadic coefficients may use the same denominator. The
construction retains the positions of the tensor factors in OpenAI's power
argument. Combining it with number-field descent gives the equivalence with
blocked comparison. We give a Lean 4 formalization of both directions.
\par\endgroup
\sect{The result}
Suppose that many copies of a tensor $Y$ can produce the corresponding
copies of $X$ up to two errors. One error is divisible by a large power
of two. The other is small in absolute value. The local matrices may act
on all copies at once. Can we fix finitely many short matrices before
being told which copies must stay together?

Let $P$ be a finite nonempty set of sites. At site $v$ let $I_v,J_v$ be
finite alphabets. Let $X$ and $Y$ be rational arrays on $\prod_v I_v$
and $\prod_v J_v$, respectively. Choose nonzero $a,b'\in\Q$ with
$t=aX$ and $u=b'Y$ integral. Below $[n]=\{1,\ldots,n\}$. We specify both tests in Section~2.

\begin{theorem}\label{thm}
For every number field $K$ one has
\[
                     X \M Y \quad\Longleftrightarrow\quad t \B u.
\]
Whenever the tests hold, the blocked witnesses can use integer matrices,
one partition per power and seed partition, and one dyadic denominator per
power. For a given test, every block has the same fixed length $q$ except
possibly one block of length at most $bq$, where $b$ bounds seed size.
\end{theorem}

\lead{Proof idea.} A finite list of short maps is useful only if its
blocks can be placed on the original copies. We keep these positions
through the power argument and choose $q$ divisible by every allowed
seed size. Equal-sized seeds then fill entire blocks, with a bounded
remainder handled exactly before scalar rounding.

The forward implication answers \eto{51}{Appendix B.2} of \cite{eto} (v1).
\href{https://hexagonmath.org/pdf/2612.04265v2\#page=51}{Version 2, Appendix B.2}
cites our earlier \href{\repo/tree/b3e64abf7861aba99c874272d8ba5de159ac6eaa}{proof draft} as reference [13].
The reverse implication is the projection argument of \cite[\S A2]{adl}.
We allow any number field for the witnesses while keeping the input arrays
rational. Both errors remain in the conclusion. Equality with exact
asymptotic restriction in three or more sites, \eto{18}{Question 4.7} of
\cite{eto}, remains open here.
\clearpage

\sect{The two tests and changes of scale}
Write $X^n=\pow{X}{n}$, with the $n$ indices at each site grouped as a
word. Thus $X^n(x)=\prod_{i=1}^n X((x_{v,i})_{v\in P})$. For matrices
$M_v$ with rows in $I_v^n$ and columns in $J_v^n$, write
\[
 (M Y^n)(x)=\sum_{y\in\prod_v J_v^n}Y^n(y)\prod_{v\in P}M_v(x_v,y_v).
\]
For rational or real arrays use the entrywise maximum norm, zero on an
empty array. For $K$-arrays let $\|\,\cdot\,\|_{\rm arch}$ also take the
maximum over all embeddings $K\hookrightarrow\mathbb C$.

\lead{Modular comparison.} In \eto{15}{Definition 4.1} of \cite{eto},
$X\M Y$ means that for each $\varepsilon>0$ and integer $c\ge1$ there is
an integer $H\ge1$ such that for every sufficiently large $n$,
\begin{equation}\label{mod}
 X^n=\sum_{i=1}^m M_iY^n+2^{cn}Z+L,\qquad
 m\le 2^{\varepsilon n},\qquad \norm L\le 2^{-cn}.
\end{equation}
Here $Z$ is integral. Entries of each site matrix are dyadic, have
absolute value at most $2^{Hn}$ and have denominators dividing $2^{Hn}$.
Expanding the common copy index of the direct sum in Eto's definition
gives exactly this sum. Conversely, concatenating the matrices along
that index reconstructs the direct-sum form.

\lead{Blocked comparison.} Fix $K$ and write $\OK$ for its integers.
For $t\B u$, given $c,\varepsilon$ as above and an integer $b\ge1$,
choose $H$ and a finite catalogue of tuples of $\OK$-matrices, each
tuple acting on a specified positive number of copies. For every
sufficiently large $n$ and every partition of $[n]$ into \emph{seeds}
of size at most $b$, require
\begin{equation}\label{block}
 t^n=\sum_{i=1}^m \lambda_i
      \bigotimes_{B\in\mathcal P_i} M_{i,B}u^{|B|}
       +2^{cn}Z+L,\qquad m\le e^{\varepsilon n}.
\end{equation}
Each $\mathcal P_i$ coarsens the seeds, each $M_{i,B}$ is catalogued,
and the product is placed back on the indicated positions. We require
$Z$ over $\OK$, $\|L\|_{\rm arch}\le 2^{-cn}$, and
$\lambda_i=k_i/2^{d_i}$ with $k_i\in\OK$, $0\le d_i\le Hn$ and
$\|\lambda_i\|_{\rm arch}\le2^{Hn}$. This is the test of \cite[\S A2]{adl},
extended from totally imaginary fields with the same bounds. Changing the
base of the term budget just rescales $\varepsilon$.

\lead{Scaling.} We have $X\M Y$ iff $aX\M b'Y$. Indeed, to scale $X$,
multiply \eqref{mod} by a dyadic approximation to $a^n$ with denominator
$2^{Dn}$. Choose $D$ so that the rounding error times $\norm X^n$ is
at most $2^{-cn-1}$. Ask first for precision $c+D+\ell$, with
$2^\ell\ge 2(1+|a|)$. Divisibility survives and the scaled low error is
at most $2^{-cn-1}$.
To replace $Y$ by $b'Y$, first request precision $c+1$ and write
$S_n=\sum_i M_i(b'Y)^n$. The height and count bounds give
$\norm{S_n}\le 2^{Fn}$ for some fixed $F$. Replace $(b')^{-n}S_n$ by
$r_n S_n$, taking $r_n$ dyadic within $2^{-(F+c+1)n}$ of $(b')^{-n}$
by rounding on that grid. This changes the low error by at most
$2^{-cn-1}$ and leaves the high error intact. Each multiplier has linear
height and can be absorbed at one site. Apply the reciprocal scales to
reverse both steps.
\clearpage

\sect{Amplification with the order of positions retained}
We give the power argument underlying OpenAI's \texttt{Pump.punch}
\cite{lean}. Its useful feature here is the order of the quantifiers.
The block length can be any sufficiently large integer, and the same
alphabet then works for all numbers of blocks.

\begin{lemma}[Ordered powers]\label{power}
Assume $t\M u$ for nonzero integral arrays. Fix integers $p,R\ge1$.
For every sufficiently large $q$ there is a finite indexed alphabet
of arrays $w_i$ in the format of $t^q$. Each is a dyadic multiple of
an integral local image of $u^q$ or of a coordinate vector. For every
$N\ge1$ there is a list $\mathcal U_N$ of words of length $N$ with
\begin{align}
 (t^q)^{\otimes N}
 &=\sum_{\alpha\in\mathcal U_N}\bigotimes_{j=1}^N w_{\alpha_j}
      +2^{pqN}Z_N+L_N,\label{ordered}\\
 |\mathcal U_N|&\le 2^{qN/R},\qquad
 \norm{L_N}\le 2^{-pqN},\qquad Z_N\ \text{integral}.\nonumber
\end{align}
All words use the same ordered positions.
\end{lemma}

\begin{proof}
Let $s=|P|$, $D=\prod_v|I_v|$, $U=\max(1,\norm t)$ and
$W=\max(1,\sum_y|u(y)|)$. Take $\eta,\delta>0$ with $\delta<1$ and
$\eta+2\delta\log_2 D<1/R$. Choose positive integers $A,J,B,C$, in order,
such that
\begin{align*}
 A\delta &>p+1+\log_2(U+1), & J&>A+1+\eta+\log_2 W,\\
 B\delta &>J+p,             & C&\ge\max(A+1,B).
\end{align*}
This choice precedes the unknown height bound in \eqref{mod}.

\lead{A single block.} Apply \eqref{mod} at precision $C$ and rate
$\eta/2$ to get a height rate $H$. For each large $q$, split every local
matrix into signed binary digits,
\[
 M=\sum_{j=-Hq}^{Hq}2^j M_j,\qquad (M_j)_{xy}\in\{-1,0,1\}.
\]
Distributing over the $s$ sites gives at most
$2^{\eta q/2}(2Hq+1)^s\le 2^{\eta q}$ terms for large $q$. Each is a
power of two times an integral image of norm at most $W^q$, by summing
over the input words. Transfer all terms with exponent below $-Jq$
to the low error. Their total norm is at most
$2^{(\eta-J+\log_2 W)q}\le 2^{-(A+1)q}$. Thus
\[
 T=t^q=\sum_{i=1}^m G_i+H_0+L_0,\quad
 m\le 2^{\eta q},\quad H_0\in 2^{Bq}\Z^{D^q},\quad
 \norm{L_0}\le 2^{-Aq}.
\]
Each retained $G_i$ has denominator dividing $2^{Jq}$. By the displayed
identity, $L_0$ has this denominator bound too. No upper bound on
$\norm{H_0}$ will be used.
\clearpage

\lead{Many low factors.} Expand $T^{\otimes N}$ into ordered words
on $G_1,\ldots,G_m,H_0,L_0$. First remove words with more than $\delta N$
low factors. For each exact set of low positions, sum freely at every
other position. The resulting product has $L_0$ on the selected positions
and $T-L_0$ elsewhere. Since $\norm{T-L_0}\le (U+1)^q$, the removed
sum has norm at most
\[
          2^N\,2^{-Aq\delta N}(U+1)^{qN}\le 2^{-pqN}.
\]
This summation allows cancellation even when individual high factors
are very large.

\lead{Many high factors.} Among the remaining words remove those with
$h>\delta N$ high factors. Each entry of such a word belongs to
$2^{Bqh-Jq(N-h)}\Z\subseteq 2^{pqN}\Z$. Their sum therefore has the
required divisibility.

\lead{Counting the survivors.} Expand each surviving occurrence of
$H_0$ or $L_0$ in coordinate vectors. Each costs at most $D^q$ choices.
There are at most $3^N$ patterns of good, high and low positions. The
number of resulting words is at most
\[
                  3^N\,2^{\eta qN}D^{2\delta qN}\le 2^{qN/R}
\]
for every sufficiently large $q$, uniformly in $N$. All letters come from
the original length-$q$ decomposition. This proves \eqref{ordered}.
\end{proof}

\sect{A common coarsening}
Fix the test parameters $c,\varepsilon,b$ in \eqref{block}. Set $p=c+1$
and choose an integer $R$ with $(\log 2)/R<\varepsilon/2$, where $\log$
is natural. Choose $q$ as in Lemma~\ref{power}, divisible by every integer
from $1$ through $b$. For each size $s$, take batches of $q/s$ whole seeds
of that size. Each batch gives a block of length $q$. Fewer than $q$
positions remain in each size class. Combining all leftovers gives
\[
                     n=qN+r,\qquad 0\le r\le bq.
\]
Use one block for the $r$ positions if $r>0$. The resulting ordering of
the positions is shared by the two arrays, all sites and every summand.

\begin{center}
\includegraphics[width=.95\linewidth]{batching.pdf}\par
\parbox{.95\linewidth}{\small\textbf{Figure 1.} An example with $b=3$ and
$q=6$. Each capsule is a seed and each dot a position. The remainder
can be longer than a full block. Its size is still bounded independently of $n$.}
\end{center}
\clearpage

\sect{Construction of the blocked witnesses}
\begin{proof}[Proof of the forward implication of Theorem~\ref{thm}]
By scaling we may start with $t\M u$. If $t=0$, the empty sum suffices.
If $t\ne0$ but $u=0$, choose $x$ with $t(x)\ne0$ and $2^c>|t(x)|$.
At the constant word $x^n$, \eqref{mod} puts the integer $t(x)^n$ within
$2^{-cn}<1$ of a multiple of $2^{cn}$. Equality is impossible since
$0<|t(x)|^n<2^{cn}$. This also treats empty alphabets. Henceforth both
arrays are nonzero.

\lead{Turning letters into local maps.} Choose a joint input $y_0$ with
$u(y_0)\ne0$. For a desired joint output word $x$ of length $\ell$, at
site $v$ take the matrix with a single $1$ in row $x_v$ and column
$(y_{0,v})^\ell$. Its product with the other sites selects a single
input. For this tuple of matrices $E_x$ we get
\[
                   E_x u^\ell=u(y_0)^\ell\,\mathbf e_x .
\]
Consequently every letter of Lemma~\ref{power} is a rational scalar times
an integral local image of $u^q$. The scalar may now have an odd
denominator. We will round it after forming the product.

\lead{Handling the remainder.} Use the coarsening of Section~4.
Tensor \eqref{ordered} with the exact $t^r$ and put the positions back
in their original order. Expand $t^r$ using the same coordinate construction,
at a cost of at most $D^r$ terms. When $r=0$, use the empty product.
The catalogue needs only the finitely many full-block matrices and
the choices for $1\le r\le bq$. If an order within blocks is prescribed,
include the finitely many simultaneous input and output permutations.
The term count is at most
\[
              D^{bq}2^{qN/R}\le D^{bq}e^{\varepsilon n/2}
                      \le e^{\varepsilon n}
\]
for all large $n$. The high error stays divisible by $2^{pqN}$ since
$t^r$ is integral. The low error has norm at most $U^r2^{-pqN}$.
Uniformly in the seeds, $pqN=(c+1)(n-r)\ge cn+1+r\log_2 U$ for large
$n$. Hence the high error qualifies and the low error uses at most
$2^{-cn-1}$.

\lead{One rounding step.} Write the sum as $\sum_i d_i Z_i$ with
$d_i\in\Q$ and $Z_i$ integral products of block images. There is a fixed
integer $h\ge1$ with $m,|d_i|,\norm{Z_i}\le 2^{hn}$. Indeed the lists
are finite and a product contains at most $n$ nonempty blocks. Round
every $d_i$ to a multiple of $2^{-(c+2h+2)n}$. The change per entry is
at most
\[
               2^{hn}2^{hn}2^{-(c+2h+2)n}\le 2^{-cn-1}.
\]
For instance, the rounded numerator has magnitude at most
$2^{(c+3h+2)n}+1$. A single height rate therefore bounds both the
rounded coefficients and the common denominator exponent. Only the low error changes. Every entry is
rational, so the same bounds hold at all embeddings. This proves
\eqref{block} with the stated uniformity.
\end{proof}
\clearpage

\sect{Descent from a number field}
\begin{proof}[Proof of the converse of Theorem~\ref{thm}]
Assume $t\B u$. We follow \cite[\S A2]{adl}, using a multiplication
coordinate for the projection. Let $d=[K:\Q]$ and choose any integral
basis $e_1,\ldots,e_d$ with coordinate functions $b_i\colon K\to\Q$.
Fix an index $j$ and put
\[
                      \pi(x)=b_j(xe_j).
\]
This $\Q$-linear map fixes $\Q$ since $\pi(1)=1$. It maps $\OK$ into
$\Z$ because $\OK$ is closed under multiplication. In particular the
high error retains its divisibility. This choice avoids a denominator
from the normalized trace. For example, the algebraic integer
$(1+\sqrt 5)/2$ has normalized trace $1/2$ in $\Q(\sqrt 5)$.

Let $e_i^*$ denote the trace-dual basis. The identity
$b_i(x)=\operatorname{Tr}_{K/\Q}(xe_i^*)$ gives
\[
  |b_i(x)|\le
  \left(\sum_{\sigma:K\hookrightarrow\mathbb C}|\sigma(e_i^*)|\right)
  \max_\sigma|\sigma(x)|.
\]
Replacing $e_i^*$ by $e_je_j^*$ gives the corresponding bound for
$\pi$. Take $C\ge1$ large enough for all these bounds.

\lead{Group by site before expanding.} For a desired modular precision
$c$ and rate $\varepsilon$, use singleton seeds, precision $c+a_0$ with
$2^{a_0}\ge C$ and exponential rate $\varepsilon(\log 2)/2$ in
\eqref{block}. Within each term, group all its block matrices at each
site into a single integral matrix on words. Its entries are products of
at most $n$ entries from a fixed finite catalogue. They have at most
exponential size under every embedding. Reindexing by that term's
tiling gives precisely the original product of images.

For a term with scalar $k/2^e$ and global site entries $v_p$, expand
the product in the basis before summing over input words. We obtain
\begin{equation}\label{proj}
 \pi\left(k\prod_{p\in P}v_p\right)
 =\sum_{\substack{1\le i\le d\\ g:P\to[d]}}
 b_i(k)\,\pi\left(e_i\prod_{p\in P}e_{g(p)}\right)
             \prod_{p\in P} b_{g(p)}(v_p).
\end{equation}
The middle factor comes from a fixed table of integers. Divide by $2^e$ and absorb
the scalar at one site. The numerator $k$ has archimedean sizes at
most $2^{2Hn}$, so the new dyadic matrices have linear height. Each
term contributes at most $d^{|P|+1}$ product images, independent of
$n$. Thus their number is at most $d^{|P|+1}2^{\varepsilon n/2}
\le 2^{\varepsilon n}$ for large $n$.

Since $t,u$ are rational, $\pi$ passes through the input entries and
fixes the target. The projected low error has norm at most
$C2^{-(c+a_0)n}\le 2^{-cn}$. The high error lies in $2^{cn}\Z$
entrywise. We have proved $t\M u$. Section~2 gives $X\M Y$.
\end{proof}
\clearpage

\sect{Scope and formal verification}
\lead{Changing fields.} For rational inputs the same comparison holds
over every number field as soon as it holds over one. Indeed, descend
to the modular test by Section~6, then apply Section~5 over the desired
field. This replaces whole families of witnesses. The argument can
change the height rate, the catalogue and the threshold for the powers.

\lead{Scope of the conclusion.} A sum of product images in the ordinary
asymptotic restriction order must give the target exactly. The low
error in \eqref{block} can be made very small while the high error can
still be large in absolute value. There is no step above that makes
both vanish. Theorem~\ref{thm} concerns two descriptions of the
two-error order.

\lead{Formal statement.} The accompanying
\href{\repo/tree/v1.0.0}{versioned source} \cite{code} uses Lean 4.36.0.
The main declaration \src{FieldResult.lean}{Eto.matrix\_iff\_adl}
takes arbitrary nonzero rational clearings. The following files locate
the principal definitions and arguments. The estimates in Section~3
explain the ordered-power result directly. The formalization invokes
the existing Lean power theorem.

\begingroup\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.42\linewidth}p{.52\linewidth}@{}}
\src{Coordinates.lean}{Coordinates}, \src{BlockDefinition.lean}{BlockDefinition}
 & The predicates \texttt{Dyadic} and \texttt{ADL}.\\
\src{OAI/NumberTheory/EllipticRank/Star/Power/Punch.lean}{Punch}, \src{Regroup.lean}{Regroup}
 & Ordered powers and a seed-preserving bijection.\\
\src{Round.lean}{Round}, \src{Concrete.lean}{Concrete}, \src{BlockLift.lean}{BlockLift}
 & Rounding and common integer witnesses.\\
\src{BlockForget.lean}{BlockForget}, \src{Expansion.lean}{Expansion}, \src{Project.lean}{Project}
 & Global site maps, \eqref{proj} and projection.\\
\src{FieldResult.lean}{FieldResult}
 & Equivalence and field independence.\\
\end{tabular}
\par\endgroup

Run \texttt{lake build FieldResult} for the Lean target.
The \src{Verification.md}{verification record} details the 61 axiom
reports and the shared dependency export checked by Nanoda, lean4lean,
Lean's kernel and con-ron. Reported axioms are confined to propositional
extensionality, classical choice and quotient soundness. The mathematical
interpretation of the formal definitions requires separate review.

\lead{Contributions.} David Gehring is project lead and responsible
maintainer. OpenAI Codex, including the collaborating session called
Astra and delegated agents, generated proof development, verification
code and manuscript text. We credit Eto for posing the question,
OpenAI for the power construction, and \cite{adl} for the projection,
batching and rounding ideas.

\end{document}